\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=223mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{RGB}{35,77,100}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={Sharp cubic bounds and stability for doubly centered matrices},
 pdfauthor={a1gaoshanlaiyige}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\la}{\lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\bp}{b_p^{(k)}}
\newcommand{\bq}{b_q^{(m)}}
\newcommand{\Sp}{\bp(\bq)\tr}
\begin{document}
\begin{center}
{\LARGE\bfseries Sharp cubic bounds and stability\\[4pt]
for doubly centered matrices\par}
\vspace{10pt}
{\large a1gaoshanlaiyige\par}
\smallskip
28 December 2026
\end{center}

\begin{abstract}
How large can the sum of the cubes of the entries of a real matrix be
when every row and column sums to zero and the Frobenius norm is one?
We determine the maximum and all equality cases. The sharp one-dimensional
constants multiply except in size \(3\times3\). In size \(3\times4\),
both ranks one and two attain the maximum. If both dimensions are
at least three and their sum is at least eight, the squared distance
to a maximizing product is at most 2400 times the relative deficit.
We deduce a sharp skewness bound for permutation sums.
\end{abstract}

\section{The extremal problem}
Call a real \(k\times m\) matrix \(A\) \emph{centered} if \(A\one=0\)
and \(A\tr\one=0\). Use the Euclidean inner product on entries,
with norm \(\norm\cdot\). For \(k,m\ge2\) put
\[
 T(A)=\sum_{i,j} A_{ij}^3,\qquad
 \la_n=\frac{n-2}{\sqrt{n(n-1)}},\qquad
 b_p^{(n)}=\frac{n e_p-\one}{\sqrt{n(n-1)}} .
\]
The vector \(b_p^{(n)}\) has zero sum, norm one and cubic sum
\(\la_n\), the sharp third moment in this normalization
\cite[Eq.~(4)]{sharma}. The product \(P_{pq}=\Sp\) therefore gives
\(T(P_{pq})=\la_k\la_m\). We may transpose to arrange \(k\le m\).

\begin{theorem}\label{main}
Let \(2\le k\le m\). For centered \(A\) of norm one the maximum of \(T(A)\) is
\[
 \begin{cases}
  1/\sqrt{18}, & k=m=3,\\
  \la_k\la_m, & \text{otherwise}.
 \end{cases}
\]
If \(k=2\), the cubic vanishes identically. For \(k=m=3\), the
maximizers are the row and column permutations of
\((3I-\one\one\tr)/\sqrt{18}\). For \((k,m)=(3,4)\), the maximizers
form the two-parameter family in Section~\ref{small}.

In the remaining range \(4\le k\le m\) or \(k=3,\ m\ge5\), put
\(\alpha=\la_k\la_m\). The only maximizers are the \(P_{pq}\), and
\begin{equation}\label{st}
 \min_{p,q}\norm{A-P_{pq}}^2\le 2400\left(1-\frac{T(A)}{\alpha}\right).
\end{equation}
\end{theorem}
Negation gives all minima. The coefficient in \eqref{st} is not optimized.

\newpage
\section{Centering the squares}
We first record a proof of the classical fourth moment estimate
\cite{dalen}. For \(x\in\R^n\) with \(\sum_i x_i=0\), let
\(S=\sum_i x_i^2\). Then
\begin{equation}\label{quartic}
 \sum_i x_i^4\le H_n S^2,\qquad
 H_n=\frac{n^2-3n+3}{n(n-1)}=\la_n^2+\frac1n .
\end{equation}
Indeed, expansion gives
\begin{align*}
 &\sum_{i,j}(x_i-x_j)^2\left[(n-2)(S-x_i^2-x_j^2)-(x_i+x_j)^2\right]\\
 &\hspace{35mm}=2\left[(n^2-3n+3)S^2-n(n-1)\sum_i x_i^4\right].
\end{align*}
Each off-diagonal term is nonnegative by Cauchy--Schwarz on the
remaining \(n-2\) entries, and the diagonal terms vanish. Equality
holds at \(b_p^{(n)}\). We will not need the equality conditions in
\eqref{quartic}.

For the rest of the proof, \(A\) is centered of norm one. Write
\(B_{ij}=A_{ij}^2\), and let \(r_i=\sum_j B_{ij}\), \(c_j=\sum_i B_{ij}\).
Both \(r\) and \(c\) are probability vectors. Set
\[
 R=\norm r^2,\qquad C=\norm c^2,\qquad U=\norm B^2 .
\]
Applying \eqref{quartic} to every row and every column yields
\begin{equation}\label{rc}
 U\le H_m R,\qquad U\le H_k C .
\end{equation}
The same argument controls the error in replacing \(B\) by the
product of its margins. For each \(j\) with \(c_j>0\) write
\(v_j=B_{\cdot j}/c_j\). Then \(\sum c_j v_j=r\) and
\(\norm{v_j}^2\le H_k\). Omitting zero columns, we get
\begin{align}
 V:=\norm{B-rc\tr}^2
 &=\sum_j c_j^2\norm{v_j-r}^2
 \le\sum_j c_j\norm{v_j-r}^2 \notag\\
 &=\sum_j c_j\norm{v_j}^2-R\le H_k-R .\label{variance}
\end{align}
Transposing gives \(V\le H_m-C\).

Let \(Z\) be the orthogonal projection of \(B\) onto centered matrices.
Explicitly,
\[
 Z_{ij}=B_{ij}-\frac{r_i}{m}-\frac{c_j}{k}+\frac1{km}.
\]
Its margins vanish. The subtracted terms are constant along rows
or columns, hence orthogonal to every centered matrix. Thus
\begin{equation}\label{orth}
 T(A)=\ip AZ,\qquad
 \norm Z^2=\ip BZ= U-\frac Rm-\frac Ck+\frac1{km}.
\end{equation}
These variance bounds will also control the shape of near maximizers.

\newpage
\section{The maximum and the product approximation}\label{regular}
For this section and Section~\ref{stab} assume \(4\le k\le m\) or
\(k=3,\ m\ge5\). Put
\[
 g=H_kH_m-\frac{H_k}{m}-\frac{H_m}{k}=\alpha^2-\frac1{km}.
\]
It is positive since \(n\la_n^2=(n-2)^2/(n-1)\) increases from
\(1/2\) at \(n=3\) to \(4/3\) at \(4\) and \(9/4\) at \(5\). In particular
\(km\alpha^2\ge9/8\).

Multiply the bounds in \eqref{rc} by \(1-1/(kH_k)\) and \(1/(kH_k)\),
respectively. Both weights are nonnegative. Substitution into
\eqref{orth} cancels the \(C\) term and gives
\begin{equation}\label{gap}
 T(A)^2\le\norm Z^2\le\alpha^2-g(1-R/H_k)\le\alpha^2 .
\end{equation}
More precisely, the slack in the middle inequality is
\[
 \alpha^2-g(1-R/H_k)-\norm Z^2
 =\left(1-\frac1{kH_k}\right)(H_mR-U)+\frac{H_kC-U}{kH_k}.
\]
The estimate with \(C/H_m\) in place of \(R/H_k\) also holds. The
products \(P_{pq}\) attain the bound. To recover a product from \(A\),
define
\[
 D=(r-\one/k)(c-\one/m)\tr,\qquad Q=D/\alpha,\qquad
 \eps=1-T(A)/\alpha .
\]

\begin{lemma}\label{d}
For the above sizes,
\begin{align}
 \norm{\alpha A-Z}^2+ \frac g{H_k} V
 &\le 2\alpha^2\eps,\label{res}\\
 \norm{A-Q}^2&\le 2(1+H_k/g)\eps .\label{rank}
\end{align}
\end{lemma}
\begin{proof}
Expand the squared norm in \eqref{res}, using \eqref{orth},
\eqref{gap} and \(V\le H_k-R\). Since \(Z-D=B-rc\tr\), apply
\(\norm{X+Y}^2\le (1+1/t)(\norm X^2+t\norm Y^2)\) with
\(X=\alpha A-Z,\ Y=Z-D,\ t=g/H_k\). Division by \(\alpha^2\)
gives \eqref{rank}.
\end{proof}

If \(T(A)=\alpha\), \eqref{gap} and its transpose force
\(R=H_k,\ C=H_m\), and \eqref{rank} gives \(\alpha A=D\).
Taking the squared norm of row \(i\) and using
\(\norm{c-\one/m}^2=H_m-1/m=\la_m^2\), we find
\[
 (r_i-1/k)^2=\la_k^2 r_i,\qquad
 r_i\in\left\{\frac{k-1}{k},\,\frac1{k(k-1)}\right\}.
\]
As \(\sum_i r_i=1\), exactly one entry, say \(r_p\), takes the
larger value. Thus \(r-\one/k=\la_k\bp\), and likewise
\(c-\one/m=\la_m\bq\). It follows that \(A=P_{pq}\).

\newpage
\section{Small dimensions and all remaining equality cases}\label{small}
If \(k=2\), the rows are negatives of each other. It remains to
consider \(k=3,\ m\in\{3,4\}\). In each column use the coordinates
\[
 x_j=A_{1j},\qquad y_j=A_{2j}-A_{3j},\qquad
 z_j=\frac{\sqrt3\,x_j+\mathrm i y_j}{\sqrt2}.
\]
The column is \((x_j,(-x_j+y_j)/2,(-x_j-y_j)/2)\tr\).
Its squared norm is \((3x_j^2+y_j^2)/2\) and its cubic sum is
\(3(x_j^3-x_j y_j^2)/4\). Therefore the problem becomes
\begin{equation}\label{complex}
 \sum_j z_j=0,\qquad \sum_j |z_j|^2=1,\qquad
 T(A)=\frac1{\sqrt6}\operatorname{Re}\sum_j z_j^3 .
\end{equation}
This is an isometric real change of coordinates. Rank one corresponds
to the \(z_j\) lying on a single real line through the origin.

\paragraph{Three columns.}
The zero sum gives \(\sum_j z_j^3=3z_1z_2z_3\). By the arithmetic
and geometric mean inequality,
\[
 \operatorname{Re}(3z_1z_2z_3)\le 3|z_1z_2z_3|\le 1/\sqrt3 .
\]
Positive equality requires \(|z_j|=1/\sqrt3\) for all \(j\) and
\(z_1z_2z_3>0\) real. Three equal-length nonzero vectors summing
to zero form an equilateral triple. Writing the phases as
\(u,u\omega,u\omega^2\) with \(\omega=\exp(2\pi\mathrm i/3)\),
the product condition gives \(u^3=1\). This gives precisely the
permutations of the normalized centered identity in Theorem~\ref{main}.
The value \(1/\sqrt{18}\) exceeds \(\la_3^2=1/6\).

\paragraph{Four columns.}
Put \(w_j=z_1+z_{j+1}\) for \(1\le j\le3\). The inverse relation is
\[
 \begin{pmatrix}z_1\\z_2\\z_3\\z_4\end{pmatrix}
 =\frac12\begin{pmatrix}
  1&1&1\\1&-1&-1\\-1&1&-1\\-1&-1&1
 \end{pmatrix}
 \begin{pmatrix}w_1\\w_2\\w_3\end{pmatrix}.
\]
Its columns are orthonormal, and expansion yields
\(\sum z_j^3=3w_1w_2w_3\). The preceding inequality gives
\(T(A)\le1/\sqrt{18}=\la_3\la_4\). All maximizers are given by
\[
 (w_1,w_2,w_3)=\frac1{\sqrt3}
 \big(e^{\mathrm i s}, e^{\mathrm i t},e^{-\mathrm i(s+t)}\big),
 \qquad s,t\in\R/(2\pi\mathbb Z).
\]
For example, \((s,t)=(0,0)\) gives rank one and \((0,\pi/2)\)
gives rank two. Here \(g=-1/36\), so the positive coefficient
used in \eqref{gap} is absent.

\newpage
\section{Distance to a maximizing matrix}\label{stab}
Return to the sizes of Section~\ref{regular}. The explicit product \(Q\)
need not have norm one. We control its length and its cubic sum before
choosing two distinguished coordinates.

\paragraph{Length and distance.}
Write \(Q=uv\tr\), where
\(u=(r-\one/k)/\la_k\) and \(v=(c-\one/m)/\la_m\).
Each factor has zero sum. Also,
\[
 1-\norm u^2=(H_k-R)/\la_k^2,\qquad
 1-\norm v^2=(H_m-C)/\la_m^2 ,
\]
so their norms are at most one. From \eqref{gap},
\(g(1-R/H_k)\le\alpha^2-T(A)^2\le2\alpha^2\eps\),
and similarly for \(C\). Hence
\[
 1-\norm Q^2\le (1-\norm u^2)+(1-\norm v^2)
 \le \frac{2\alpha^2}g
 \left(\frac{H_k}{\la_k^2}+\frac{H_m}{\la_m^2}\right)\eps .
\]
We have \(g\ge\alpha^2/9\). The ratio
\(H_n/\la_n^2=1+(n-1)/(n-2)^2\) decreases for \(n\ge3\), and
\(\la_n^2\) increases. If \(k\ge4\), the sum of ratios is at most
\(7/2\), and \(H_k/g\le9(7/4)/\la_4^2=189/4\).
If \(k=3,\ m\ge5\), the sum is at most \(3+3/2\), and
\(H_k/g\le9\cdot 3/\la_5^2=60\). By \eqref{rank} we obtain
\begin{equation}\label{numbers}
 1-\norm Q^2\le81\eps,\qquad d^2:=\norm{Q-A}^2\le122\eps .
\end{equation}

\paragraph{Cubic comparison.}
For any centered \(E,X\), projection of the entrywise square of
\(E/\norm E\) and \eqref{gap} give
\(\big|\sum E_{ij}^2X_{ij}\big|\le\alpha\norm E^2\norm X\).
This also holds for \(E=0\). With \(E=Q-A\), expand exactly:
\[
 T(Q)= T(A)+3\ip ZE+\sum_{i,j} E_{ij}^2(2A_{ij}+Q_{ij}).
\]
The last term is at least \(-3\alpha d^2\).
Since \(2\ip AE=\norm Q^2-1-d^2\), the linear term is controlled by
\[
 \frac{\ip ZE}{\alpha}\ge
 \ip AE-4\norm{Z/\alpha-A}^2-\frac{d^2}{16}
 \ge\frac{\norm Q^2-1-d^2}2-8\eps-\frac{d^2}{16},
\]
where the last inequality uses \eqref{res}. Thus
\begin{equation}\label{compare}
 1-\frac{T(Q)}\alpha
 \le25\eps+\frac32(1-\norm Q^2)+\frac{75}{16}d^2
 \le\frac{5747}{8}\eps .
\end{equation}

\newpage
\paragraph{Choosing the coordinates.}
We need a one-sided bound that keeps track of the largest coordinate.

\begin{lemma}\label{round}
Let \(x\in\R^n,\ n\ge3,\ \sum_i x_i=0,\ \norm x\le1\).
Choose \(p\) maximizing \(x_p\). Then
\[
 t(x):=\sum_i x_i^3
 \le\la_n\ip{x}{b_p^{(n)}},\qquad \ip{x}{b_p^{(n)}}\ge0.
\]
\end{lemma}
\begin{proof}
Write \(M=x_p\ge0\), \(S=\norm x^2\). Applying Cauchy--Schwarz to
the other coordinates gives \(nM^2\le(n-1)S\). Expand
\(\sum_i(M-x_i)((n-1)x_i+M)^2\ge0\) to obtain
\[
 (n-1)^2t(x)
 \le(n-1)(n-3)MS+nM^3
 \le(n-1)(n-2)MS .
\]
The claim follows from \(S\le1\) and
\(\la_n\ip{x}{b_p^{(n)}}=(n-2)M/(n-1)\).
\end{proof}

If \(t(u)\) and \(t(v)\) are both negative, negate both factors of
\(Q\). If their product is nonnegative and one vanishes, the next
inequality is automatic. Choosing the largest coordinates after this
possible sign change gives, by Lemma~\ref{round},
\[
 T(Q)=t(u)t(v)\le\alpha\ip{Q}{P_{pq}} .
\]
Indeed, if the product is negative the right side is nonnegative.
Consequently
\(\norm{Q-P_{pq}}^2\le2(1-T(Q)/\alpha)\).
The weighted triangle inequality and \eqref{numbers}--\eqref{compare}
now give
\[
 \norm{A-P_{pq}}^2
 \le\frac92 d^2+\frac97\norm{Q-P_{pq}}^2
 \le\left(\frac92\cdot122+\frac97\cdot\frac{5747}{4}\right)\eps
 \le2400\eps .
\]
This completes Theorem~\ref{main}.

The nearest product can also be found without constructing \(Q\).
For every centered \(A\) we have
\[
 \ip{A}{P_{pq}}=\sqrt{\frac{km}{(k-1)(m-1)}}\, A_{pq}.
\]
It suffices to select a largest entry of \(A\). In particular
\eqref{st} bounds how far that entry can fall below the largest
possible value.

\paragraph{Order of the deficit.}
The exponent in \eqref{st} cannot be increased. Fix \(p,q\), and put
\(w=(e_i-e_j)/\sqrt2\) for distinct \(i,j\ne p\). Along
\(A(t)=(\bp\cos t+w\sin t)(\bq)\tr\) we have
\[
 \frac{T(A(t))}{\alpha}
 =\cos^3 t-\frac3{k-2}\cos t\,\sin^2 t .
\]
For small \(t\), \(P_{pq}\) remains the nearest of the finitely many
maximizers. The squared distance is \(2-2\cos t\sim t^2\), while
the relative deficit is asymptotic to \(3kt^2/(2(k-2))\).

\newpage
\section{Two applications}\label{applications}
\subsection{Skewness of permutation sums}
Fix \(3\le k\le m\). Let \(\pi\) be a uniform injection of
\(\{1,\ldots,k\}\) into \(\{1,\ldots,m\}\). For a nonzero centered
matrix \(A\), put \(Y_A=\sum_i A_{i,\pi(i)}\). This variable has
mean zero. Pad \(A\) with zero rows to obtain a square centered
array and restrict a uniform permutation to the first \(k\) indices.
The moment identities of Ellis, Filmus and Friedgut
\cite[Lemma~5]{eff} give
\[
 \E Y_A^2=\frac{\norm A^2}{m-1},\qquad
 \E Y_A^3=\frac{m\,T(A)}{(m-1)(m-2)}.
\]
In particular \(W_A=\sqrt{m-1}\,Y_A/\norm A\) is standardized.
Theorem~\ref{main} implies the following statement.

\begin{corollary}
The largest skewness \(\E W_A^3\) among these arrays is
\[
 \sigma_{k,m}=
 \begin{cases}
  1, &k=m=3,\\
  \sqrt m\,\la_k,&\text{otherwise}.
 \end{cases}
\]
The equality cases are positive multiples of the maximizing matrices
in Theorem~\ref{main}. In the range of \eqref{st},
\[
 \min_{p,q}\E\big[(W_A-W_{P_{pq}})^2\big]\le
 2400\left(1-\frac{\E W_A^3}{\sigma_{k,m}}\right).
\]
\end{corollary}
Indeed the second moment identity applied to \(A/\norm A-P_{pq}\)
gives the distance exactly. More explicitly,
\(W_{P_{pq}}=\sqrt m\,(\bp)_i\) if \(\pi(i)=q\), with value
zero if \(q\) does not occur. Each possible row \(i\) has probability
\(1/m\) of being chosen by this rule.

For \(k=m=n\ge4\), any nonconstant
permutation sum can first be centered by subtracting the row and
column means of the array and adding the grand mean. This subtracts a
constant from the sum. The sharp positive skewness is
\((n-2)/\sqrt{n-1}\). It is realized by the standardized indicators
\((n\mathbf{1}_{\{\pi(p)=q\}}-1)/\sqrt{n-1}\).

\subsection{Simplex coordinates}
Let \(p_1,\ldots,p_m\) be the vertices of a centered regular simplex
of unit vectors in \(\R^{m-1}\). For vectors \(z_i\) in that space
with \(\sum_i z_i=0\) and \(2\sum_i\norm{z_i}^2=1\), put
\(X_{ij}=\ip{z_i}{p_j}\). The Gram matrix of the simplex is
\(m(I-\one\one\tr/m)/(m-1)\), so the coordinate map is a scaled
isometry onto the zero-sum hyperplane. Thus \(X\) runs through all
centered matrices of squared norm \(m/(2(m-1))\). For \(k\ge3,\ m\ge4\)
the maximum of \(\sum_{ij}\ip{z_i}{p_j}^3\) is
\((m/(2(m-1)))^{3/2}\la_k\la_m\), using transposition if needed.
This is the cubic calculation in the spherical energy notes
\cite{notes}. No assertion about globally optimal point configurations
is needed.

\newpage
\section{Verification and provenance}\label{verification}
The accompanying
\href{https://github.com/a1gaoshanlaiyige/math-research-notes/tree/main/cubic}{source package}
contains a Lean 4.26.0 development, a dependency lock and independent
integer checks. The main Lean statements are in the namespace
\texttt{Cubic}. Here is the correspondence.

\begin{itemize}
\item \texttt{upper} gives the squared bound for all \(k,m\ge2\)
over a linearly ordered field. Over the reals, \texttt{sharp}
constructs a matrix attaining the nonnegative maximum and bounds
every absolute cubic sum by this value.
\item \texttt{positive\_equality} characterizes the product maximizers.
\texttt{equality\_three} and \texttt{equality\_four} express the two
exceptional equality criteria in real coordinates. They test the three
squared moduli, the vanishing imaginary part and the sign of the real
part. The complex parametrizations in Section~\ref{small} are their
geometric interpretation.
\item \texttt{stability} bounds the error of the explicit product in
\eqref{rank}, before division by \(\alpha^2\).
\texttt{uniform\_stability} proves \eqref{st} with existentially
quantified indices. The order example and the applications in
Section~\ref{applications} are outside the formalization.
\end{itemize}

The build checks 18 Lean inputs and reports dependencies of 68 theorems
on the standard axioms of Lean. Three intentionally false variants are
rejected. Separately, \texttt{check.py} completes the last row and column
of 27,076 nonzero ternary blocks, adds 624 tests in size \(3\times3\)
and checks 900 constructed examples. It evaluates both permutation
moment formulas by enumerating 32,488 injections across 45 arrays.
These finite checks use exact arithmetic.

\medskip\hrule\medskip
\noindent\small\textbf{Contributions and status.}
a1gaoshanlaiyige participated in the research and verification of the
original notes. OpenAI Codex (GPT-6) reworked the proof, derived the
quantitative estimates and the permutation application, wrote the
English paper and produced the Lean and Python checks. This revision
is primarily AI-generated. Only part has been checked and understood
by a human. There has been no external peer review. No priority is
claimed. The original manuscript text is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\end{document}